%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={When sparse principal submatrices obey the semicircle law},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 60B20, 15B52, 42C15},
  pdfkeywords={semicircle law, principal submatrices, random erasures, Parseval frames}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother


\title[When sparse principal submatrices obey...]{When sparse principal submatrices obey the semicircle law}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 31, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $11$ of $11$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif} and \url{https://mathdiscoveries.org/results/when-sparse-principal-submatrices-obey-semicircle-law}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Take deterministic real symmetric $n\times n$ matrices with zero diagonal and mean row energy tending to $s>0$. Sample a uniform principal submatrix of order $k\to\infty$ with $q=k/n\to0$ and divide by $\sqrt q$. Weak convergence in probability to the semicircle of variance $s$ holds exactly when row energies approach $s$ in mean absolute deviation and squared entry and eigenvalue tails vanish at every positive multiple of $\sqrt q$ and $1/\sqrt q$, respectively. For real $p>2$ we characterize simultaneous convergence of the law and expected absolute $p$th moment. With these tests and uniformly bounded row energies we separate the moment's spectral and pair contributions. Consider real constant-diagonal Parseval frames of limiting aspect in $(0,1)$ satisfying the entry test, with white input independent of the erased set $S$, $m\ge2$ and nonnegative exit weights positive at exit $m+1$. Bounded entry power of order $2m$ yields a pair correction to optimal shared loss. Tightness of the conditional optimum gives its expansion in probability. It can converge in probability while the shared optimum diverges. Companion page and archive: \url{https://mathdiscoveries.org/results/when-sparse-principal-submatrices-obey-semicircle-law}.
\end{abstract}

\maketitle

\section*{What survives a random restriction?}
Choose a few coordinates of a large symmetric matrix and keep the corresponding rows and columns together. Every entry now shares its selection variables with an entire row and column. The second moment of the rescaled sample has a simple expectation, yet even knowing its limit tells us little about the shape of the spectrum. A few large entries can use up much of this energy. So can a few coherent directions made up of small entries.

First, we test how evenly the matrix distributes its energy among rows. Second, we measure how much energy lies in large entries. Third, we do the same for large eigenvalues. These three tests on the original matrix characterize weak convergence. For higher moments the two exceptional contributions behave differently. A large eigenvalue can survive the restriction almost deterministically, whereas both endpoints of a large entry have to be selected. This distinction matters when an iterative decoder must use the same steps for many erasure patterns.

\paragraph{Precedents.}
Gurevich and Hadani obtained a semicircle law for random subdictionaries of incoherent orthonormal bases \cite{gh}. Chan and Xiong obtained one for samples of codewords with dual distance at least five \cite{cx}. The abstracts of two further studies describe a Marchenko--Pastur law for samples from mutually unbiased bases \cite{mub} and a log-determinant gap for uniform subframes \cite{logdet}. We treat arbitrary real symmetric arrays and prove necessity as well. Concentration about the mean spectral distribution \cite{cl} leaves its identification to a separate argument. Estimating Schatten norms by sampling entries \cite{ko} poses another question. Row variance and Lindeberg conditions also arise for independent entries \cite{chin}. We know the earlier work \cite{gkk,girko} only through a zbMATH author summary and a review, respectively. Criteria based on dependence among entries \cite{kra,cat} and limit theory for free sums \cite{bp,ms} concern other ways of generating a matrix law.

Our restriction bound is related to noncommutative Rosenthal inequalities \cite{jx}. We give a direct proof for the positive sums we need. Sparse counts of edges between independently sampled vertices have a limit theory of their own \cite{bmm}. Here the marks can vary by edge and grow without bound. We need a transform estimate at fixed sample size even when the exponent diverges.

\paragraph{Erased measurements.}
Two unpublished studies by Tyler B. Hughes consider the same iteration. \emph{The repeated-basis exception to the moment criterion for shared residual decoding} uses the same expression for the loss in terms of the erased block as (9) below. \emph{A universal correction for rare erasures in shared early-exit reconstruction} treats four steps with $n=2d$ and random erasure counts. Here the count is deterministic and tends to infinity while its fraction tends to zero.

Moment bounds for erased frames \cite{hzg,thesis,shmom} and expansions by distinct indices \cite{hz} anticipate the fourth moment calculation below. Fixed sampling proportions lead to questions about MANOVA and related laws \cite{manova,survey,kun,mmp,shman,bla}. A weak limit at a fixed positive proportion gives no error estimate on our shrinking scale. Worst-case erasure error \cite{bod} and dropout regularization \cite{bank} give other criteria for comparing frames.

The polynomial expression for average quadratic risk is familiar from spectral optimization \cite{ps,cun}. Residual polynomials occur also in accelerated Landweber iteration \cite{erb}. We know Hanke's work \cite{hanke} through Erb's account alone. Factoring a terminal polynomial into steps \cite{blog} leaves their order to be chosen. Here every positively weighted exit charges for the prefix ending there, and all prefixes must come from a single ordered list. Our optimization is restricted to the steps for a fixed frame. It does not resolve the choice of frame.

\section{Statements}

Take integers $n\to\infty$ and $1\le k=k_n\le n$ with $k\to\infty$ and $q=k/n\to0$. Let $A=A_n$ be deterministic, real symmetric of order $n$, with zero diagonal and $n^{-1}\operatorname{tr}A^2\to s\in(0,\infty)$. Write $[n]=\{1,\dots,n\}$. We use spectral calculus, count eigenvalues with multiplicity and write $u_+=\max(u,0)$. Set
\[
 r_i=\sum_j A_{ij}^2,\qquad X=\sqrt q A,\qquad C=A/\sqrt q=X/q.
\]
Let $S$ be a uniform $k$-subset of $[n]$, let $Y=C[S,S]$ be the principal submatrix indexed by $S$ in increasing order, and put $\mu=k^{-1}\sum_j\delta_{\lambda_j(Y)}$. Write $\sigma_s$ for the probability measure on the real line with Lebesgue density $(2\pi s)^{-1}\sqrt{(4s-x^2)_+}$. All entry sums are ordered unless otherwise indicated. For real $p\ge2$ put
\[
 M_p=\int |x|^p\,d\mu,\quad b_p=\int |x|^p\,d\sigma_s,\quad
 D_p=\frac{q^2}k\sum_{ij}|C_{ij}|^p,\quad H_p=\frac1k\operatorname{tr}|X|^p,\quad
 Z_p(S)=\frac1k\sum_{i,j\in S}|C_{ij}|^p.
\]
Here $|T|=(T^\top T)^{1/2}$, with traces counting multiplicities. We use the conditions
\[
\begin{array}{ll}
 (\mathrm{R})& n^{-1}\sum_i|r_i-s|\to0,\\
 (\mathrm{E})& n^{-1}\sum_{ij} A_{ij}^2\mathbf{1}_{|A_{ij}|>\varepsilon\sqrt q}\to0,\\
 (\mathrm{F})& n^{-1}\sum_j\lambda_j(A)^2\mathbf{1}_{|\lambda_j(A)|>\varepsilon/\sqrt q}\to0,
\end{array}
\]
where the last two hold for every $\varepsilon>0$.

Weak convergence in probability means convergence in probability against each bounded continuous real test function. A nonnegative sequence $W_n$ is tight if $\lim_{R\to\infty}\limsup_n\mathbb P(W_n>R)=0$. The scalar Laplace parameter $t$ is real and positive. In (6) the inner upper limit may be $+\infty$.

\subsection{Erasure model}

For the frame assertion let $1\le d=d_n<n$ be integral, let $I_j$ denote the identity of positive integral size $j$, put $I=I_n$ and let $E$ be real $n\times d$, $E^\top E=I_d$, $P=EE^\top$ with constant diagonal $a=d/n\to\alpha\in(0,1)$. Take $A=P-aI$, $s=\alpha(1-\alpha)$. Put $M=\operatorname{diag}(\mathbf{1}_{i\notin S})$. Independently of $S$ take centered $x\in\mathbb R^d$ of covariance $I_d$. Fix an integer $m\ge2$. For an ordered list of real steps $(\theta_0,\ldots,\theta_m)$ define $z_j\in\mathbb R^d$ from $z_0=0$ for $j=0,\ldots,m$ by
\[
 z_{j+1}=z_j+\theta_j E^\top M(MEx-Ez_j).
\]
Fix real weights $w_2,\ldots,w_{m+1}\ge0$ with $w_{m+1}>0$. Write $J_q$ for the infimum over real deterministic $\theta_0,\ldots,\theta_m$ of
\[
 \sum_{j=2}^{m+1} w_j q^{1-j} \mathbb E\|z_j-x\|^2/k .
\]
Write $J_q(S)$ for the analogous infimum with $S$ fixed and expectation over $x$ only, allowing the steps to depend on $S$. In both problems the input law is the same for every erased set $S$. For $t=(t_1,\ldots,t_m)\in\mathbb R^m$, $1\le i\le m$, real $y$ and distinct $u,v\in[n]$, define
\[
 Q_i(y)=\prod_{b=1}^i(y-t_b).
\]
\[
 B_m=\min_{t\in\mathbb R^m}\sum_{i=1}^m w_{i+1}\alpha^2(1-\alpha)^{-2i}\int Q_i^2\,d\sigma_s,
\]
\[
 L_{uv}=|C_{uv}|^{2m}(\alpha^2+|P_{uv}|^2).
\]
The vector norm is Euclidean. A single ordered list of steps serves all exits, independent of the input and, in the shared problem, of the sample. The shared expectation averages over both $S$ and $x$. The vector $t$ in $B_m$ is separate from the scalar Laplace parameter. The pairs $u\ne v$ in the loss formulas are ordered.

\subsection{Assertions}
The pair probability at fixed size is $\pi_2=k(k-1)/(n(n-1))$ for $n>1$. Thus $\mathbb E Z_p=(\pi_2/q^2)D_p$. This explains the scale of $D_p$, but controlling a mean and controlling a typical sample lead to different tests. The truncation at one in (4) lets a very rare entry have an arbitrarily large mark.

\begin{theorem}\label{thm:main}
Weak convergence $\mu\Rightarrow\sigma_s$ in probability is equivalent to the conjunction of (R), (E) and (F).
\end{theorem}

\begin{theorem}\label{thm:moment}
For each real $p>2$, weak convergence in probability to $\sigma_s$ together with $\mathbb E M_p\to b_p$ is equivalent to
\[
 n^{-1}\sum_i |r_i-s|^{p/2}\to0,\qquad D_p+H_p\to0. \tag{1}
\]
\end{theorem}

For the next three statements take real $p>2$, assume (R), (E), (F) and suppose $\sup_{n,i}r_i<\infty$. There is no bound imposed on $D_p$ or $H_p$.

\begin{theorem}\label{thm:split}
The expected absolute error in separating the two contributions satisfies
\[
 \mathbb E|M_p-b_p-H_p-Z_p(S)|=o(1+D_p+H_p). \tag{2}
\]
\end{theorem}

\begin{theorem}\label{thm:laplace}
For every fixed $t>0$,
\[
 \mathbb E e^{-t(M_p-b_p)}
 =\exp\left\{-tH_p-q^2\sum_{i<j}(1-e^{-2t|C_{ij}|^p/k})\right\}+o(1). \tag{3}
\]
\end{theorem}

\begin{theorem}\label{thm:prob}
Convergence of the absolute moment in probability has the criterion
\[
 M_p\longrightarrow b_p\ \text{in probability}
 \quad\Longleftrightarrow\quad
 H_p\to0,\quad q^2\sum_{i<j}\min(1,|C_{ij}|^p/k)\to0. \tag{4}
\]
\end{theorem}

For finite attainment we can drop the asymptotic assumptions and allow arbitrary erasure sets.

\begin{proposition}\label{prop:attain}
Let $n,d,k,m$ be any nonnegative integers. Let $E$ be a real $n\times d$ matrix with $E^\top E=I_d$, allowing the empty identity, and let $x$ have any centered law with covariance $I_d$. Take real weights with $w_j\ge0$ for $2\le j\le m+1$. The shared loss attains its infimum over real step lists. For every $S\subseteq[n]$ the loss with $S$ fixed also attains its infimum, with $k$ unchanged even when $|S|\ne k$.

Here the shared average uses all $k$-subsets with the same input law for each, and is zero if $k>n$. In both losses take division by zero and negative powers of zero to give zero. Thus both losses vanish if $k=0$, $n=0$ or $m=0$, the last case by the empty sum.
\end{proposition}

We now resume all assumptions of the erasure model, including $m\ge2$ and $w_{m+1}>0$. Put $p=2m$ and $c=w_{m+1}(1-\alpha)^{-2m}$.

\begin{proposition}\label{prop:minimum}
For $0<\alpha<1$ and the stated weights the minimum defining $B_m$ exists.
\end{proposition}

\begin{theorem}\label{thm:frames}
Under (E), $J_q=O(1)$ if and only if $D_p=O(1)$.
\end{theorem}

\begin{theorem}\label{thm:shared}
Under (E) and $D_p=O(1)$,
\[
 J_q=B_m+c\,\frac{q^2}k\sum_{u\ne v}L_{uv}+o(1).
\]
\end{theorem}

\begin{theorem}\label{thm:sample}
Under (E) and $D_p=O(1)$,
\[
 J_q(S)=B_m+c\,\frac1k\sum_{\substack{u,v\in S\\u\ne v}}L_{uv}+o_{\mathbb P}(1). \tag{5}
\]
\end{theorem}

\begin{proposition}\label{thm:tight}
Under (E) the following three conditions are equivalent.
\[
 \begin{gathered}
 J_q(S)\ \text{is tight},\qquad Z_p(S)\ \text{is tight},\\
 \lim_{t\downarrow0}\limsup_n q^2\sum_{i<j}\left(1-e^{-2t|C_{ij}|^p/k}\right)=0.
 \end{gathered}\tag{6}
\]
\end{proposition}

\begin{theorem}\label{thm:extension}
Under (E) and any one of the conditions in (6), the conditional expansion (5) holds even if $D_p$ is unbounded.
\end{theorem}

\begin{theorem}\label{thm:joint}
For every fixed pair of sampling sequences $n,k$ as above, Theorems~\ref{thm:main}--\ref{thm:prob} hold for every admissible array under their respective hypotheses. Simultaneously, for every frame sequence satisfying (E), every white input law as specified above and every admissible depth and weights, the conclusions of Proposition~\ref{prop:attain} at each index (for every subset), of Proposition~\ref{prop:minimum} and of the results from Theorem~\ref{thm:frames} through Theorem~\ref{thm:extension} hold under their respective hypotheses.
\end{theorem}
This last statement collects the quantifiers of the two problems. It adds no uniform rate. We track it separately and exclude it from the count of main results. The source audit covers all 16 claims of the finding, including 14 marked as main. Two pairs share declarations, leaving 14 distinct statements in this paper.

\subsection{Two specializations of the weak law}
Here are the precise overlaps with \cite{gh,cx}. In both computations let $G$ be the Gram matrix of $n$ unit vectors in dimension $r$ and put $A=\sqrt{r/n}(G-I)$. Then $Y=\sqrt{r/k}(G[S,S]-I_k)$. If $G^2=(n/r)G$, all row energies equal $1-r/n$ and $\sqrt q\|A\|_{\mathrm{op}}\le\sqrt{k/r}$ for $n\ge r$. Thus if $r/n\to0$ and $k/r\to0$ we need only check (E).

For a disjoint union of $b\to\infty$ real orthonormal bases with cross inner products bounded by $K/\sqrt r$ for fixed $K$, $n=br$ and each basis contributes the identity to the frame operator. All entries of $C$ have modulus at most $K/\sqrt k$. This includes the real overlap with the power scale $k\sim r^{1-\varepsilon}$, $0<\varepsilon<1$, in prime dimensions in \cite{gh}. The argument here allows arbitrary dimensions and $k\to\infty$ with $k/r\to0$. It makes no assertion for arbitrary complex dictionaries.

For the binary linear codes in \cite{cx}, take all $n$ words of length $r$ as sign vectors normalized by $\sqrt r$. Dual distance at least five implies that the projection onto any four or fewer distinct coordinates is onto, since a missing direction gives a nonzero dual word supported there. Uniform linear images are uniform on their range. Thus constants, single signs and products of two distinct signs form an orthonormal family on the code. This gives $n\ge1+r+\binom r2$ and column orthogonality gives the Gram identity. For each fixed word the fourth moment of its inner product with a uniform word is $(3r^2-2r)/r^4$ by expanding and pairing signs. Consequently
\[
 \frac{1}{nq}\sum_{ij}A_{ij}^4\le\frac3k.
\]
This implies (E) by bounding the squared tail by the fourth moment divided by $\varepsilon^2q$. The selection uses distinct words. The two applications above concern the weak limit only and are separate from the formal theorem count.

\section{Restriction and the weak law}
The proof notes in \texttt{data/\allowbreak{}proof.md} in the \texttt{paper/} folder of this paper's public repository group the statements differently. Their first theorem covers Theorems~\ref{thm:main}--\ref{thm:prob}, their second covers the frame case of Propositions~\ref{prop:attain}--\ref{prop:minimum} and Theorems~\ref{thm:frames}--\ref{thm:sample}, and their subsequent proposition gives Proposition~\ref{thm:tight} and Theorem~\ref{thm:extension}.

Use $\tau=\operatorname{tr}/k$ in every dimension, normalized Schatten norms $\|U\|_p^p=\tau |U|^p$ and operator norm $\|\cdot\|_\infty$. For symmetric zero-diagonal $Z$ substitute $Z$ for $X$ throughout $r,H,D,Y$, writing $T Z=Z[S,S]/q$ for the sample and $\mathcal R_p=n^{-1}\sum r_i^{p/2}$. For fixed real $p\ge2$, fixed size or independent Bernoulli selectors of rate $q$, we claim
\[
 H_p+\mathcal R_p+D_p\asymp_p\mathbb E\|TZ\|_p^p . \tag{7}
\]
We work eventually, with $n\ge4$, $k\ge2$. Write $\pi_j$ for inclusion of $j$ specified distinct labels, $(k)_j/(n)_j$ with falling factorials or $q^j$ respectively, and $\rho=q^2/\pi_2\to1$.

\paragraph{Inverse (proof notes, third through fifth lemmas for both directions).}
Lift any symmetric sample $W$ by $\mathcal L W=(q/\pi_2)\operatorname{off}\mathbb EW$ after zero padding, deleting the diagonal. Off diagonal $(\mathcal L W)_{ij}/q=\mathbb E_{ij} W_{ij}$ with subscripts forcing inclusion, so $\mathcal L TZ=Z$ and Jensen gives $r_i(\mathcal L W)\le\rho\mathbb E_i(W^2)_{ii}$. Hence $D_p,\mathcal R_p$ of the lift are bounded by constants times $\mathbb E\tau |W|^p$, since entry powers sum to at most the sum of row norms to power $p$, itself at most $\operatorname{tr}|W|^p$ by diagonal Jensen. In particular $H_2(\mathcal L W)=D_2(\mathcal L W)\le\rho\mathbb E\tau W^2$. If $\|W\|_\infty\le K$, averaging quadratic forms costs a factor $q$ before rescaling, so $\|\mathcal L W\|_\infty\le2\rho K$. Cut $W$ spectrally at modulus $u/(4\rho)$. The low part lifts to norm at most $u/2$, so each unit eigenvector of the lift above modulus $u$ has image of length at least $u/2$ under the lifted high part. By the quadratic estimate their count is at most $4\rho u^{-2}\mathbb E\sum_{|w|>u/(4\rho)}w^2$ over eigenvalues of $W$. Integration against $pu^{p-1}du$ gives the bound for $H_p$, $p>2$.

\paragraph{Positive sums.}
For independent selectors $\delta_i$ of rate $u$, $G=\sum\delta_i v_iv_i^\top$, $B=\mathbb EG$, $a>1$, $\eta>0$,
\[
 \mathbb E\operatorname{tr}G^a\le(1+\eta)\operatorname{tr}B^a+C_{a,\eta}u\sum\|v_i\|^{2a}. \tag{8}
\]
Indeed $f(t)=v^\top(D+tvv^\top)^{a-1}v$, $D\ge0$, satisfies $f(0)\le f(1)\le(1+\epsilon)f(0)+C_{\epsilon,a}\|v\|^{2a}$. Scale to unit $v$. For $0<b=a-1<1$ use operator monotonicity from integrating $x/(x+r)$ against $r^{b-1}dr$, and $(D+I)^b\le D^b+I$. For $b=1$, $f^\prime=1$. For $b>1$ in the current eigenbasis $f'$ averages divided differences of $x^b$ with weights $v_i^2 v_j^2$ (differentiate polynomials then approximate the derivative uniformly). Thus $0\le f'\le2b f^{1-1/b}$ by bounding each quotient by $b(x_i^{b-1}+x_j^{b-1})$ and applying Hölder. Integrating with $f$ regularized by adding a positive constant then taking it to zero gives $f(1)^{1/b}\le f(0)^{1/b}+2$. Now expand $\operatorname{tr}G^a$ over selected vectors. Conditioning on all other selectors, replace forced presence by the unconditioned average using the two bounds for $f$. The main term is at most $(1+\epsilon)\mathbb E\operatorname{tr}BG^{a-1}$, giving (8) by Young with $(1+\epsilon)^a\le1+\eta$.

For independent row and column masks on $Z/q$, apply (8) at $a=p/2$ (equality of means at one) first to rows after column selection. This bounds expected normalized power by a constant times $u^a$ times expected column-restricted power plus $u/k$ times the expected sum of restricted row norms to power $p$. Applying (8) to columns and to squared entries within each row gives, writing $B=Z/q$, a constant times $k^{-1}(u^p\operatorname{tr}|B|^p+u^{1+p/2}\sum_i(\sum_j B_{ij}^2)^{p/2}+u^2\sum_{ij}|B_{ij}|^p)$. This has scale $H_p+\mathcal R_p+D_p$ for $u\sim q$. For principal Bernoulli sampling keep only edges across an independent fair bipartition. Their conditional mean is half the matrix, so convexity reduces to the rectangular bound on one crossing block and its transpose. For fixed size use a random permutation prefix of independent binomial length with rate $u=q(1+k^{-1/4})$. Its length exceeds or equals $k$ with probability $1-o(1)$ by Chebyshev. Compression decreases Schatten norms, proving (7). The same coupling gives (8) at fixed size with $u=q$ by monotonicity, starting with smaller $\eta$.

\paragraph{Reduction.}
Changes $o(1)$ in $\|\cdot\|_2$ preserve (R) by Cauchy--Schwarz, and (E),(F) by matching entries or coupling eigenvalues with squared eigenvector overlaps. The latter coupling has squared cost $\operatorname{tr}(Z-X)^2$. Use $x^2\mathbf1_{|x|>t}\le4(x-y)^2+4y^2\mathbf1_{|y|>t/2}$. Likewise (7) transfers weak limits by bounded Lipschitz tests.

Given the weak limit, clip $Y$ at modulus $K>2\sqrt s$. Since $\mathbb EM_2=H_2/\rho\to s$, subtraction of the clipped second moment gives vanishing mean squared error. Lift the clipped sample to $Z$. By the inverse estimates $\|Z-X\|_2=o(1)$ and $r_i(Z),Z_{ij}/q,\|Z\|_\infty$ are uniformly bounded. Thus (7) bounds all expected powers and the fourth tends to $2s^2$. For $Z$ this fourth moment equals
\[
 (\pi_4/q^4)H_4+2(\pi_3-\pi_4)\mathcal R_4/q^3+(\pi_2-2\pi_3+\pi_4)D_4/q^2 .
\]
Indeed two labels alternate, three repeat either opposite pair (subtract alternations), four give the remainder. Since mean energy tends to $s$, the limiting coefficients $1,2,1$ force row variance and $H_4+D_4$ to vanish. This implies all three tests.

Conversely remove rows and columns with $r_i>2s$, losing $o(1)$ in quadratic norm by (R), or omit removal for uniformly bounded rows. With this updated $X$ put
\[
 H=X\mathbf1_{|X|>1}\ \text{spectrally},\quad L_{ij}=X_{ij}\mathbf1_{|C_{ij}|>1},\quad Z=X-\operatorname{off}H-L .
\]
Both cuts have vanishing quadratic norm. Since $|H|,H^2\le X^2$, entries of $H$ are $O(q)$ and squared row norms $O(q)$. Absolute row sums of $L$ are bounded by $r_i$. Hence $Z$ has the same three uniform bounds as the clipped lift. By transfer and splitting powers at arbitrary small thresholds its row variance and $H_4+D_4$ vanish too.

\paragraph{Walk induction (proof notes, (21)--(24)).}
Write $B=Z/q$, $V=TZ$ with independent selectors. Use $\langle f\rangle=k^{-1}\mathbb E\sum_{i\in S}f_i=n^{-1}\sum_i\mathbb E_i f_i$ and $[g]=k^{-1}\mathbb E\sum_{i\ne j\in S}g_{ij}=(q/n)\sum_{i\ne j}\mathbb E_{ij}g_{ij}$. Diagonal powers and row sums of $K^a_{ij}=|(V^a)_{ij}|^2$ are bounded in every finite vertex $L^r$ by Jensen and (7). Products of such kernels on any fixed tree, with vertex factors bounded in all these norms, sum over all maps into $S$ to $O(1)$ after expectation and division by $k$, or $o(1)$ if one factor vanishes in these norms. Indeed eliminate leaves using Hölder and, for row sum $D$ of $K$, weighted Cauchy--Schwarz giving $\langle |Kf|^r\rangle^2\le\langle D^{2r-1}\rangle\langle D|f|^{2r}\rangle$ for $r\ge1$.

Put $c_0=1,c_1=0,\ \beta_h=\sum_{u=0}^{h-1}c_uc_{h-1-u},\ c_{h+1}=s\beta_h$ for $h\ge1$, with nonnegative walk lengths. For $U=V^h$ let $N_h$ be its forced pair mean with zero diagonal. We prove simultaneously
\[
 \langle |U_{ii}-c_h|^2\rangle+[|N_h-\beta_h B|^2]+[|U_{ij}|^4]=o(1).
\]
At one this follows from $D_4(Z)\to0$. For $1\le a<h$ the off-diagonal row maxima of $K^a$ thus vanish in vertex $L^2$ and by interpolation in every finite order.

With endpoints forced, variance is bounded by the expected sum of squared changes on deleting each selected free label $l$ (reveal selectors successively and apply Jensen to each martingale difference). Inclusion-exclusion over visits to $l$ expresses $\Delta_l U_{ij}$ as a signed sum of $(V^a)_{il}(V^b)_{lj}$ times diagonal powers at $l$, with $1\le a,b<h$. After squaring, bound by a constant times the sum of squared terms. For $i=j$ replace the first kernel by its vanishing row maximum, leaving a tree. Thus mean diagonal variance vanishes. For pairs, square the variance bound using Jensen within the forced law. This gives a cycle $i,l,j,l',i$ on one sample. Removing its first edge by the same maximum leaves a tree even allowing coincident images. Hence $[(\operatorname{Var}_{ij}U_{ij})^2]=o(1)$. Also $[\operatorname{Var}_{ij}(U_{ij}^2)]=o(1)$ since $|\Delta(U^2)|^2\le8U^2|\Delta U|^2+2|\Delta U|^4$ entrywise. In the triangle remove $il$, and in the doubled path replace one copy of each edge by its maximum.

Now $\mathbb E_i U_{ii}=q\sum_j B_{ij}N_{h-1}(j,i)$ tends in vertex mean square to $c_h$ by Cauchy--Schwarz, bounded $q\sum_jB_{ij}^2$ and its mean square convergence to $s$. Let $F_v(i,j)$ sum walks of length $v$ never returning to $i$, zero on the diagonal. By last departure, off diagonal $U_{ij}=\sum_{u<h}(V^u)_{ii} F_{h-u}(i,j)$. Solving recursively shows squared row norms of $F_v$ bounded in every finite vertex order by Hölder. Forcing only $j$ in $\sum_{l\in S}B_{il}(V^{v-1})_{lj}$ and conditioning on presence of $i$ gives
\[
 (1-q)\mathbb E_{ij}F_v(i,j)+qN_v(i,j)=B_{ij}\mathbb E_j(V^{v-1})_{jj}+q(BN_{v-1})_{ij}.
\]
In pair $L^2$ for $1\le v\le h$, $N_v$ is bounded by (7), the first right term approaches $c_{v-1}B$ by bounded energies, and the last vanishes by induction, bounded $\|qB\|_\infty$ and $(q/n)\sum_{ij}|q(B^2)_{ij}|^2=H_4(Z)$, with $N_0=0$. Thus the forced means of $F_v$ approach $c_{v-1}B$. In last departure replacing diagonal factors by $c_u$ costs vanishing pair mean square by interpolation to fourth order and the row bounds. This gives the claimed $N_h$. Its fourth pair sum vanishes by interpolating the error with bounded sixth sums from (7), and using $D_4(Z)\to0$. Finally $\mathbb E_{ij}U_{ij}^4=\operatorname{Var}_{ij}(U_{ij}^2)+(\operatorname{Var}_{ij}U_{ij}+N_h(i,j)^2)^2$, closing induction.

Hence $\tau V^h\to c_h$ in $L^1$ since $|S|/k\to1$ there. These are semicircle moments (odd zero, even generating function $F=1+szF^2$ by the recursion or integration of the density). The compactly supported limit determines weak convergence by moments. Coupling permutation prefixes transfers this to fixed size by interlacing since the length discrepancy is $o_{L^1}(k)$. All fixed absolute moments converge in $L^1$ by (7) at higher orders. Transfer proves Theorem~\ref{thm:main}.

\section{Separation of the moment}
Fix $p>2$ under the hypotheses of (2). Keep the decomposition $Z,H,L$ above without removing rows, now with $V=TZ$ at fixed size. Use a threshold $h\to\infty$ so slow that $h^{p-2}$ times the squared entry tail in (E) at one tends to zero. Thus entries $|C_{ij}|\le h$ contribute $o(1)$ to $D_p$ by splitting at arbitrarily small constants. For $1<|C_{ij}|\le h$ the corresponding part of $X$ has bounded absolute row sums and bounded energies of vanishing mean, so both spectral and row powers vanish too. By (7) the sample of this intermediate part is negligible in expected normalized $p$th power.

\paragraph{Edges.}
The graph $|C_{ij}|>h$ has maximum degree $\Delta=O(1/(qh^2))$. Given inclusion of a vertex, its chance of a sampled neighbor is $O(q\Delta)$. Keep any deterministic subset $A'$ of edges, writing $Y'$ for $Y$ with discarded edges zeroed, $Z'$ for the sampled entry sum restricted to retained edges and $D'$ for the analogous restriction of $D_p$. Let $I'$ be the matrix of isolated retained pairs in the sample. Dropping the other retained pairs costs $o(1)D'$ both in expected entry sum and expected normalized Schatten power of the discarded part. Indeed for symmetric edge matrix $W$ with degrees $d_i$,
\[
 \operatorname{tr}|W|^p\le\sum_{W_{ij}\ne0}d_i^{p/2}d_j^{p/2-1}|W_{ij}|^p.
\]
For unit eigenvectors use $\|Wv\|^2\le\sum_j v_j^2\sum_i d_i W_{ij}^2$, Jensen with weights $v_j^2$ then over neighbors, and sum over an eigenbasis. Given a sampled pair, the count $N$ of other sampled neighbors of either endpoint has factorial moments of order $l\ge1$ bounded by $(2q\Delta)^l$ by conditional inclusion. Hence $\mathbb E[\mathbf1_{N>0}(1+N)^{p-1}]=o(1)$ by rounding up to an integer power. This controls the degree product on nonisolated pairs, and $\pi_2\le q^2$ gives the claims uniformly.

\paragraph{Gram estimate.}
Put $D=|H|$, $J=\operatorname{sign}H$, let $U$ have columns $D^{1/2}e_i/\sqrt q$ for $i\in S$, and let $Q_0$ delete endpoints of all sampled graph edges before thinning. Write $Q_1=I$, $G_j=UQ_jU^\top$, $B_j=Q_jU^\top JUQ_j$. We have $\tau D\le\tau H^2=o(1)$, $\tau D^p=H_p+o(1)$ by (F) splitting below one, and $D_{ii}=O(q)$. Thus the sampled diagonal of $H$ divided by $q$ costs $o(1)$ in expected normalized power. Bounded column lengths and (8) give
\[
 (1-O(q\Delta))D\le\mathbb EG_j\le D,\qquad
 \mathbb E\tau G_j^p\le\mathbb E\tau G_1^p\le(1+\eta)\tau D^p+O_\eta(\tau D).
\]
The lower bound uses conditional survival given inclusion. Jensen and eigenvalue monotonicity therefore bound the expected trace power of the midpoint with $D$ from below by $(1-O(q\Delta))^p\tau D^p$. By the Schatten Clarkson inequality (midpoint and half-difference powers sum to at most the average power), letting $\eta\downarrow0$ after normalization gives $\mathbb E\|G_j-D\|_p^p=o(1+H_p)$. To see the midpoint inequality, write $A,B$ for the squared absolute values of the midpoint and half-difference. Then $A+B$ averages the original squares, so use trace convexity after $\operatorname{tr}(A^a+B^a)\le\operatorname{tr}(A+B)^a$, $a=p/2$. Indeed on the support of $T=A+B$, the contractions $R=T^{-1/2}A^{1/2}$ and $S_*=T^{-1/2}B^{1/2}$ satisfy $RR^\top+S_*S_*^\top=I$. Apply scalar Jensen in eigenbases to $A=R^\top T R$ and similarly to $B$, assigning missing weight to zero, then sum.

The nonzero spectrum of $B_j$ equals that of $G_j^{1/2}JG_j^{1/2}$ by singular value decomposition. For positive semidefinite $R,S'$ we have $\|R-S'\|_{2p}^2\le\|R^2-(S')^2\|_p$ since on each unit eigenvector of $R-S'$ the absolute quadratic form of the difference of squares dominates the squared eigenvalue (for eigenvalue $x$ it is $|x|$ times the form of $R+S^\prime$, which dominates $|x|$), then use diagonal Jensen. Thus replacing both square roots by $D^{1/2}$ costs $o(1+H_p)$ in expected power by Schatten Hölder and Cauchy--Schwarz. Consequently
$\mathbb E|\|B_j\|_p^p-H_p|=o(1+H_p)$
by Hölder and $|x^p-y^p|\le p|x-y|(x+y)^{p-1}$ for nonnegative arguments. Also $\mathbb E\|B_1-B_0\|_p^p=o(1+H_p)$ by Clarkson since their midpoint compresses to $B_0$.

Compress $V$ off the deleted endpoints and the range of $B_0$ to $V'$. The removed projection $P'$ has expected rank $o(k)$ by the neighbor bound and $\operatorname{rank}H\le\operatorname{tr}H^2$. Thus $\mathbb E\|P'V\|_p^p\le(\mathbb E\tau P'\,\mathbb E\tau|V|^{2p})^{1/2}=o(1)$. Combining estimates gives
\[
 \mathbb E\|Y'-V'-B_0-I'\|_p^p=o(1+H_p+D'),\quad
 \mathbb E\|Q_0YQ_0-V'-B_0\|_p^p=o(1).
\]
Indeed compression kills every graph edge and sends $B_1$ exactly to $B_0$. The three summands act on orthogonal spaces. Isolated pairs have eigenvalues $\pm|C_{ij}|$, so the same power comparison yields $\mathbb E|\|Y'\|_p^p-b_p-H_p-Z'|=o(1+H_p+D')$. Taking all edges proves (2).

\paragraph{Unbounded rows.}
For necessity of (1) clip as before. Subtracting the bounded clipped moment gives vanishing expected $p$th power of the error. The inverse bounds transfer this to all three terms of (7) for the lift error. For the bounded lift the three tests give vanishing $H_p+D_p$ and row convergence in every averaged power by splitting tails. Hence (1) follows by triangle inequalities, using the row norm difference to control $|\sqrt{r_i}-\sqrt s|$ in averaged $p$th power and factoring $r_i-s$ with Cauchy--Schwarz. Conversely (1) gives all three tests by power domination. Removing rows and columns with $r_i>2s$ costs vanishing entry and spectral powers by (1) and compression. Lost energies are bounded by $2|r_i-s|$ on removed rows, elsewhere bounded with vanishing mean. Apply (7) to the difference and (2) to the remainder, proving Theorem~\ref{thm:moment}.

\paragraph{Laplace transforms.}
Mark graph edges independently with probabilities $z_e=1-e^{-ta_e}$, $a_e=2|C_{ij}|^p/k$, independently of sampling. The probability of no sampled mark equals $e^{-\lambda}+o(1)$ for $\lambda=q^2\sum z_e$. Indeed for bounded intensity the factorial moment of fixed order $j$ equals $\lambda^j+o(1)$. Each connected component with $w$ vertices costs $O_j(\lambda(q\Delta)^{w-2})$ by retaining one mark weight and growing a spanning tree using $\pi_v\le q^v$. Overlaps thus vanish. Disjoint tuples give the product since $\pi_{2j}\sim q^{2j}$ and repeats there cost at most $q^4\sum z_e^2\le q^2\lambda$ per repeated pair of positions before other factors. Alternating inclusion-exclusion gives the formula. For diverging intensity thin to arbitrary fixed intensity then send it to infinity. The same proof covers marks on isolated edges alone, since at bounded intensity nonisolated marks have expectation $O(\lambda q\Delta)$, always testing isolation in the original sampled graph even after thinning.

Conditioning on $S$ now gives $\mathbb E e^{-tZ_p}=e^{-\lambda}+o(1)$ since omitted small entries cost $o(1)$ also in the exponent. Pass to subsequences where each of $H_p,\lambda$ stays bounded or diverges. Divergence forces $M_p\to\infty$ in probability by the absolute compression estimate and the estimate for $B_0$, or by $M_p\ge Z_p$ from diagonal Jensen, respectively. Otherwise retain $a_e\le L$ for fixed $L>2$, giving $D'=O_t(L\lambda)$. The retained separation and Lipschitz continuity compare the exponentials of $-t(\|Y'\|_p^p-b_p)$ and $-t(H_p+Z')$ in mean absolute difference up to $o(1)$. Without a deleted hit these are the original expressions restricted only in the entry sum to graph edges. On a hit both original exponentials sum to at most $(1+e^{tb_p})e^{-tL}$. Let $L\to\infty$ to get (3). By clipped weak convergence $(b_p-M_p)_+\to0$ in probability. Thus the transform tends to one exactly for moment convergence in probability, since any positive fixed excess gives a fixed deficit in the exponential. Now $1-e^{-tx}\asymp_t\min(1,x)$ for $x\ge0$ gives (4).

\section{Erased frames}
For Proposition~\ref{prop:attain} put $G_S=E^\top(I-M)E$ and $R_j(\lambda)=\prod_{b=0}^{j-1}(1-\theta_b(1-\lambda))$. The recurrence gives $x-z_j=R_j(G_S)x$, so the mean squared error for fixed $S$ is $\operatorname{tr} R_j(G_S)^2$. Since $0\le G_S\le I_d$, all eigenvalues lie in $[0,1]$. Over all subsets and all eigenvalues $\lambda<1$ take the largest $(1-\lambda)^{-1}$, or one if there are none. Clip every step to the interval from zero to this endpoint. For $\lambda<1$ this cannot increase the distance to $(1-\lambda)^{-1}$, and the factor at one is constant. Thus no exit error increases. Each objective is continuous and has nonnegative coefficients on these errors, so minimizing on the compact box proves attainment.

Now take $|S|=k$ in the asymptotic model. Let $\nu$ denote either $\mu$ or $\mathbb E\mu$. For all large $n$ we have $d\ge k$. With $\lambda=a+\sqrt q\,y$, the corresponding loss equals
\[
 \mathcal J_\nu(\theta)=
 \sum_{j=2}^{m+1} w_j q^{1-j}
 \left\{\frac{d-k}k R_j(0)^2+\int R_j(\lambda)^2\,d\nu(y)\right\}.       \tag{9}
\]
Indeed the selected rows give $G_S$ and $P[S,S]$ as opposite Gram products, with identical nonzero spectra, hence the signed zero multiplicity correction $d-k$ even for $k>d$.

\paragraph{Weighted powers.}
Here $p=2m$, $r_i=a-a^2$ by idempotence, $\|A\|_\infty\le1$, so (R),(F) hold, $H=0$ eventually and $H_p\le q^{(p-2)/2}H_2=o(1)$. Assume (E). Take a compactly supported $C^1$ function $g$ equal to the square on $[0,1]$ and put $f(y)=g(a+\sqrt q\,y)y^p$. Then $|f'(y)|\le C|y|^{p-1}$ since $\sqrt q\,y$ stays bounded on the derivative support of the cutoff. Along a segment of symmetric matrices $U$ the derivative of $\tau f(U)$ is $\tau(f'(U)\dot U)$ (approximate the derivative uniformly by polynomials and integrate). Thus the retained separation gives
\[
 \tau f(Y')=\alpha^2 b_p+\frac2k\sum_{\{i,j\}\in A'[S]} L_{ij}+o_{L^1}(1+D').
\]
Indeed Hölder bounds the integrated derivative in absolute value by $C\|\dot U\|_p\sup\|U\|_p^{p-1}$, permitting replacement by $V'+I'$ with that error. Higher moments of $V'$ are bounded in expectation so the multiplier there tends to $\alpha^2$ in the integral by Lipschitz continuity. Isolated pairs give average multiplier $a^2+|P_{ij}|^2$ since $a\pm|P_{ij}|\in[0,1]$ by compression. Restore nonisolated entries by the degree estimate and replace $a$ by $\alpha$ at cost $o(1)D'$. For all edges retained, $a+\sqrt q\,Y$ (scalar added on the diagonal) is a compression of $P$, so this computes $\int\lambda^2y^p\,d\mu$ including smaller entries at extra cost $o_{L^1}(1)$.

\paragraph{Localization (proof notes, eighteenth lemma).}
With a continuous compactly supported $0\le\chi\le1$ equal to one on the semicircle support, the Gram form $\int\chi F^2\,d\nu$ on polynomials of degree at most $m+1$ dominates a fixed positive multiple of squared coefficient norm eventually (with high probability conditionally), by weak convergence and positivity on an interval. On this event take any loss at most fixed $K$. Write $R=R_{m+1}$. By (9), $R(0)=O(q^{(m+1)/2})$ and $F=q^{-m/2}R(\lambda)$ has bounded squared integral, hence bounded coefficients. Write
$F=q^{-m/2}R(0)+\lambda L(y)$.
Interpolation at $m+1$ fixed distinct points bounds coefficients of $L$ of degree at most $m$. Since $R(1)=1$, evaluating at $(1-a)/\sqrt q$ shows its degree-$m$ coefficient tends to $(1-\alpha)^{-m}$. Hence $\int\lambda^2y^{2m}d\nu=O(1)$ by leading term dominance outside a fixed interval. For shared bounded loss the expected weighted expansion therefore forces $D_p=O(1)$ since its pair term dominates $\alpha^2 D_p/\rho$.

Now $F$ has degree $m+1$ and every coefficient limit polynomial has degree $m$. Pass to subsequences with convergent coefficients and extended real root limits. In $F(y)/F(y_*)$ for $y_*$ avoiding finite limits and limiting zeros, each escaping factor tends to one and each other factor stays linear. Thus exactly $m$ roots stay bounded in $y$, uniformly by contradiction along subsequences. Their factors $(\lambda-a-\sqrt q\,t_b)/(1-a-\sqrt q\,t_b)$ stay away from zero at $\lambda=0$. The remaining root $\xi$ satisfies $|\xi/(1-\xi)|=O(q^{(m+1)/2})$, hence $\xi$ has that order bound. Every charged prefix contains it since $R_j(0)^2\le K q^j/(w_j(a-q))$. Move it first preserving every charged product.

\paragraph{Uniform optimization.}
For bounded $D_p$ put $\ell_\nu$ equal to the respective pair correction without $c$ in Theorems~\ref{thm:shared} and \ref{thm:sample}. By (2), $\int|y|^p d\nu$ is bounded or conditionally tight. Lower weighted moments $\int\lambda^2 y^l\,d\nu$ converge to $\alpha^2\int y^l\,d\sigma_s$ by weak convergence and the tail bound $R^{l-p}\int|y|^p d\nu$ above modulus $R$ for $0\le l<p$. Thus uniformly for bounded $t_b$,
\[
 \int\lambda^2Q_i^2\,d\nu=\alpha^2\int Q_i^2\,d\sigma_s+\mathbf1_{i=m}\ell_\nu+o(1),\quad
 q^{-i/2}R_{i+1}(\lambda)=\frac{\lambda-\xi}{1-\xi}\frac{Q_i(y)}{\prod_{b=1}^i(1-a-\sqrt q\,t_b)}
\]
for $1\le i\le m$, errors in probability conditionally. The first identity expands bounded coefficients with top coefficient one and uses $\rho\to1$ on averaging. In integrated squares the second permits replacing the first factor by $\lambda$ and each denominator by $1-\alpha$ at cost
$O((|\xi|+|a-\alpha|+\sqrt q)(1+\int |y|^p d\nu))$
by the mean value theorem since $\lambda\in[0,1]$ and denominators stay away from zero. Dropping endpoint penalties gives the objective defining $B_m$ plus $c\ell_\nu+o(1)$ as lower bound. The objective defining $B_m$ attains its minimum since the last term controls all monic coefficients by Gram positivity, hence bounds all roots on sublevels. Use minimizing roots with $\xi=0$ and steps reciprocal to one minus each root in $\lambda$ to attain the matching upper bound with zero penalties. This trial loss is bounded or conditionally tight by the pair expectation. Thus the lower estimate applies to minimizers by fixing $K$ above the trial bound, conditionally allowing arbitrary limiting error probability then sending it to zero.

\paragraph{Tightness.}
For $W\ge0$, $(1-e^{-1})\mathbf1_{W>1/t}\le1-e^{-tW}\le tR+\mathbf1_{W>R}$. Hence the last test in (6) characterizes tightness both of $Z_p$ and of its isolated graph part by the mark argument. Tight loss gives tight weighted top moment by localization. This dominates $a^2\tau((Y_+)^p)$, itself at least $a^2/2$ times the isolated sum by Jensen on disjoint unit pair vectors $(e_i+\operatorname{sign}(C_{ij})e_j)/\sqrt2$.

Conversely tight $Z_p$ bounds the intensity at one by concavity in $t$ and (6). Retain jumps $a_e\le L$ as before. At fixed $L$, $\mathbb E\|Y'\|_p^p=O_L(1)$ and the cutoff trace estimate has absolute $o_{L^1}(1)$ error without a spectral constraint on $Y'$. On samples with no deleted hit use $Y'=Y$ and restore smaller entries. Thus the limiting upper probability of $M_p>R$ is at most $\limsup_n\mathbb P(Z_p>L)+O_L(1)/R$. Send $R$ then $L$ to infinity. For any fixed tolerance the weighted expansion fails with limiting upper probability at most the same tail of $Z_p$, tending to zero as $L\to\infty$. Hence the uniform optimization applies in probability since $\ell_\mu\le2Z_p$, proving (5) and tightness. Theorem~\ref{thm:joint} follows by conjunction.

\section{A conditional limit with divergent mean}
\begin{proposition}\label{prop:rare}
There exist frames satisfying (E) with $\alpha=1/2$ for which, for every allowed input law, $m=3$, $w_2=w_3=0$ and $w_4=1$ give $J_q(S)\to 1/4$ in probability and $J_q\to\infty$.
\end{proposition}
The Lean proof of this existence statement uses one swap with $n=2^{j+1}+2$ and $k=j+1$. Here we use a growing number of swaps to study the mean of the conditional optimum as well.

Let $N=4^j$, $j\ge1$, $k=2^j$, $n=N+k$ and $h=N/2$. Form a symmetric matrix $T$ as the direct sum of
\[
 \begin{pmatrix}0&U\\U^\top&0\end{pmatrix},\qquad
 U_{ab}=h^{-1/2}(-1)^{a\cdot b},
\]
and $k/2$ two-dimensional coordinate swaps. The row and column labels of $U$ are binary vectors of length $\log_2 h$, with dot product modulo two. Distinct rows are orthogonal by cancellation at a differing bit. Thus $T^2=I$ and $P=(I+T)/2$ projects onto a subspace of dimension $n/2$. Take an orthonormal basis of its image for the columns of $E$. Then $A=T/2$. The nonzero entries of $C$ in the two Walsh rectangles have modulus $1/(2\sqrt{hq})\to0$ and only a fraction $q$ of the rows belong to swaps. This proves (E).

Let $V$ count the swaps with both coordinates in $S$. Each survives with probability $\pi_2=k(k-1)/(n(n-1))$. Thus
\[
 \mathbb P(V>0)\le\mathbb E V=k\pi_2/2\le kq^2/2\to0.
\]
On $V=0$ only the Walsh block contributes to $Z_6$. Write $Z_6^{\mathrm W}$ for its contribution on all samples. Counting its $N^2/2$ nonzero ordered entries gives
\[
 \mathbb E Z_6^{\mathrm W}=\frac{\pi_2 N^2}{2k}(2Nq)^{-3}
 \le\frac1{16qNk}\to0.
\]
For each $\delta>0$, the probability that $Z_6>\delta$ is therefore at most $\mathbb P(V>0)+\mathbb E Z_6^{\mathrm W}/\delta\to0$. Since $\alpha^2+|P_{uv}|^2\le1/2$ for distinct indices here, the correction in (5) also tends to zero in probability. Theorem~\ref{thm:extension} gives convergence to $B_3$.

Under the substitution $x=2y$ the minimum becomes a quarter of the least squared norm of a monic real-rooted cubic under $\sigma_1$. The cubic $x^3-2x$ has real roots, is orthogonal to every polynomial of degree at most two and has squared norm $5-8+4=1$. This gives $B_3=1/4$.

The following bound on the mean conditional optimum also proves the asserted divergence of the shared optimum. The bound itself is outside the formal tally. On each complete swap the principal matrix $P[S,S]$ has a block with all four entries equal to $1/2$. Its normalized constant vector gives an eigenvalue one. The vectors from distinct complete swaps are orthogonal. Since $R_4(1)=1$ whatever the steps, each such direction costs $q^{-3}/k$ even with the sample known. Taking the infimum for each sample before averaging gives
\[
 J_q\ge\mathbb E J_q(S)\ge \frac{\mathbb E V}{kq^3}
 =\frac{\pi_2}{2q^3}\to\infty,
\]
where $\pi_2/q^2\to1$. Thus the conditional optimum itself converges to $1/4$ in probability but its expectation diverges. This comparison makes no claim about the mean error in (5).

\section*{Data availability and use of AI}
This paper's public repository contains the manuscript files in \texttt{paper/}, the Lean sources, \texttt{axioms.out}, \texttt{fidelity.json} and \texttt{receipt.json}. The arguments use no experimental estimates. AI systems developed the arguments, formalized them and prepared the manuscript. No human mathematician has yet refereed the proof.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Semicircle\penalty1000{}Criterion\penalty1000{}Sparse\penalty1000{}Random\penalty1000{}Principal\penalty1000{}Submatrices} ($1184$ declarations axiom-checked in the sealed snapshot, plus $64$ generated lemmas; $1166$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $11$ of $11$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $6$ of $6$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $14$ of $14$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 14/14 exact (automated check only). Witnesses (SemicircleCriterionSparseRandomPrincipalSubmatrices/axioms.out): 13 of 13 selected binder-inhabitation checks checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($46$ definitions, $14$ theorem signatures), $13$ of $13$ selected binder-inhabitation checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/when-sparse-principal-submatrices-obey-semicircle-law}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{1}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:main}: Weak semicircle criterion & Lean Kernel & \texttt{Semicircle\penalty1000{}Criterion\penalty1000{}Sparse\penalty1000{}Random\penalty1000{}Principal\penalty1000{}Submatrices.\allowbreak{}semicircle\_\allowbreak{}criterion} \\
Theorem~\ref{thm:moment}: Expected absolute moments & Lean Kernel & \texttt{Semicircle\penalty1000{}Criterion\penalty1000{}Sparse\penalty1000{}Random\penalty1000{}Principal\penalty1000{}Submatrices.\allowbreak{}moment\_\allowbreak{}criterion} \\
Theorem~\ref{thm:split}: Separation of spectral and pair contributions & Lean Kernel & \texttt{Semicircle\penalty1000{}Criterion\penalty1000{}Sparse\penalty1000{}Random\penalty1000{}Principal\penalty1000{}Submatrices.\allowbreak{}moment\_\allowbreak{}decomposition} \\
Theorem~\ref{thm:laplace}: Laplace transform of excess moments & Lean Kernel & \texttt{Semicircle\penalty1000{}Criterion\penalty1000{}Sparse\penalty1000{}Random\penalty1000{}Principal\penalty1000{}Submatrices.\allowbreak{}moment\_\allowbreak{}laplace} \\
Theorem~\ref{thm:prob}: Moment convergence in probability & Lean Kernel & \texttt{Semicircle\penalty1000{}Criterion\penalty1000{}Sparse\penalty1000{}Random\penalty1000{}Principal\penalty1000{}Submatrices.\allowbreak{}moment\_\allowbreak{}in\_\allowbreak{}probability} \\
Proposition~\ref{prop:attain}: Attainment for finite frames & Lean Kernel & \texttt{Semicircle\penalty1000{}Criterion\penalty1000{}Sparse\penalty1000{}Random\penalty1000{}Principal\penalty1000{}Submatrices.\allowbreak{}optima\_\allowbreak{}attained} \\
Proposition~\ref{prop:minimum}: Attainment for the limiting polynomial & Lean Kernel & \texttt{Semicircle\penalty1000{}Criterion\penalty1000{}Sparse\penalty1000{}Random\penalty1000{}Principal\penalty1000{}Submatrices.\allowbreak{}limit\penalty1000{}Optimum\_\allowbreak{}attained} \\
Theorem~\ref{thm:frames}: Bounded shared loss & Lean Kernel & \texttt{Semicircle\penalty1000{}Criterion\penalty1000{}Sparse\penalty1000{}Random\penalty1000{}Principal\penalty1000{}Submatrices.\allowbreak{}shared\penalty1000{}Optimum\_\allowbreak{}bounded\_\allowbreak{}iff} \\
Theorem~\ref{thm:shared}: Shared loss expansion & Lean Kernel & \texttt{Semicircle\penalty1000{}Criterion\penalty1000{}Sparse\penalty1000{}Random\penalty1000{}Principal\penalty1000{}Submatrices.\allowbreak{}shared\penalty1000{}Optimum\_\allowbreak{}expansion} \\
Theorem~\ref{thm:sample}: Conditional loss with bounded entry power & Lean Kernel & \texttt{Semicircle\penalty1000{}Criterion\penalty1000{}Sparse\penalty1000{}Random\penalty1000{}Principal\penalty1000{}Submatrices.\allowbreak{}sample\penalty1000{}Optimum\_\allowbreak{}expansion} \\
Proposition~\ref{thm:tight}: Three tightness criteria & Lean Kernel & \texttt{Semicircle\penalty1000{}Criterion\penalty1000{}Sparse\penalty1000{}Random\penalty1000{}Principal\penalty1000{}Submatrices.\allowbreak{}tightness\_\allowbreak{}criterion} \\
Theorem~\ref{thm:extension}: Conditional loss under tightness & Lean Kernel & \texttt{Semicircle\penalty1000{}Criterion\penalty1000{}Sparse\penalty1000{}Random\penalty1000{}Principal\penalty1000{}Submatrices.\allowbreak{}sample\penalty1000{}Optimum\_\allowbreak{}expansion\_\allowbreak{}of\_\allowbreak{}tight} \\
Theorem~\ref{thm:joint}: Joint matrix and frame statement & Lean Kernel & \texttt{Semicircle\penalty1000{}Criterion\penalty1000{}Sparse\penalty1000{}Random\penalty1000{}Principal\penalty1000{}Submatrices.\allowbreak{}sparse\_\allowbreak{}restrictions\_\allowbreak{}and\_\allowbreak{}erased\_\allowbreak{}frames} \\
Proposition~\ref{prop:rare}: Rare pairs with divergent shared loss & Lean Kernel & \texttt{Semicircle\penalty1000{}Criterion\penalty1000{}Sparse\penalty1000{}Random\penalty1000{}Principal\penalty1000{}Submatrices.\allowbreak{}rare\_\allowbreak{}pairs} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\end{document}

%% file: main.bbl
\begin{thebibliography}{99}
\bibitem{gh} Shamgar Gurevich, Ronny Hadani. The Statistical Restricted Isometry Property and the Wigner Semicircle Distribution of Incoherent Dictionaries. \url{https://arxiv.org/abs/0903.3627}.
\bibitem{cx} Chin Hei Chan, Maosheng Xiong. Random Matrices from Linear Codes and the Convergence to Wigner's Semicircle Law. \url{https://arxiv.org/abs/1907.00323}.
\bibitem{cl} Sourav Chatterjee, Michel Ledoux. An observation about submatrices. \url{https://arxiv.org/abs/0808.2521}.
\bibitem{ko} Ashish Khetan, Sewoong Oh. Spectrum Estimation from a Few Entries. \url{https://arxiv.org/abs/1703.06327}.
\bibitem{chin} Calvin Wooyoung Chin. Necessary and Sufficient Conditions for Convergence to the Semicircle Distribution. \url{https://arxiv.org/abs/2105.09519}.
\bibitem{kra} T. Krajewski, A. Tanasa, D. L. Vu. Wigner law for matrices with dependent entries - a perturbative approach. \url{https://arxiv.org/abs/1609.01873}.
\bibitem{cat} Riccardo Catalano, Michael Fleermann, Werner Kirsch. Random Band and Block Matrices with Correlated Entries. \url{https://arxiv.org/abs/2202.04707}.
\bibitem{gkk} V. Girko, W. Kirsch, A. Kutzelnigg, \emph{A necessary and sufficient condition for the semicircle law}, Random Operators and Stochastic Equations (ROSE) 2 (1994), 195--202. \url{https://doi.org/10.1515/rose.1994.2.2.195}.
\bibitem{girko} V. L. Girko, \emph{Theory of Random Determinants}, Kluwer (1990). \url{https://doi.org/10.1007/978-94-009-1858-0}.
\bibitem{bp} Hari Bercovici, Vittorino Pata. Stable laws and domains of attraction in free probability theory. \url{https://arxiv.org/abs/math/9905206}.
\bibitem{ms} Makoto Maejima, Noriyoshi Sakuma. Rates of convergence in the free central limit theorem. \url{https://arxiv.org/abs/2210.05516}.
\bibitem{bmm} Bhaswar B. Bhattacharya, Somabha Mukherjee, Sumit Mukherjee. Asymptotic Distribution of Bernoulli Quadratic Forms. \url{https://arxiv.org/abs/1912.12276}.
\bibitem{jx} Marius Junge, Quanhua Xu. Noncommutative Burkholder/Rosenthal inequalities II: applications. \url{https://arxiv.org/abs/0705.1952}.
\bibitem{hzg} Marina Haikin, Ram Zamir, Matan Gavish. Frame Moments and Welch Bound with Erasures. \url{https://arxiv.org/abs/1801.04548}.
\bibitem{thesis} Marina Haikin. Analog Coding Frame-work. \url{https://arxiv.org/abs/1809.07315}.
\bibitem{hz} Marina Haikin, Ram Zamir. Moments of Subsets of General Equiangular Tight Frames. \url{https://arxiv.org/abs/2107.00888}.
\bibitem{manova} Marina Haikin, Ram Zamir, Matan Gavish, \emph{Random Subsets of Structured Deterministic Frames have MANOVA Spectra}, Proceedings of the National Academy of Sciences 114 (2017). \url{https://doi.org/10.1073/pnas.1700203114}.
\bibitem{survey} Marina Haikin, Matan Gavish, Dustin G. Mixon, Ram Zamir. Asymptotic Frame Theory for Analog Coding. \url{https://arxiv.org/abs/2108.12618}.
\bibitem{kun} Dmitriy Kunisky. Generic MANOVA limit theorems for products of projections. \url{https://arxiv.org/abs/2301.09543}.
\bibitem{mmp} Mark Magsino, Dustin G. Mixon, Hans Parshall. Kesten-McKay law for random subensembles of Paley equiangular tight frames. \url{https://arxiv.org/abs/1905.04360}.
\bibitem{shmom} Yitzchak Shmalo. Sharp erasure Welch bounds of orders five and six. \url{https://doi.org/10.5281/zenodo.25690762}.
\bibitem{shman} Yitzchak Shmalo. Which tight frames have random subframes with the MANOVA spectrum. \url{https://doi.org/10.5281/zenodo.25690616}.
\bibitem{bla} Luca Blanchi, \emph{Optimality and Rigidity of the MANOVA Law for Random Subframes} (2026). \url{https://hexagonmath.org/abs/2612.09655}.
\bibitem{bod} Bernhard G. Bodmann, Vern I. Paulsen. Frames, Graphs and Erasures. \url{https://arxiv.org/abs/math/0406134}.
\bibitem{bank} Dor Bank, Raja Giryes. An ETF view of Dropout regularization. \url{https://arxiv.org/abs/1810.06049}.
\bibitem{ps} Fabian Pedregosa, Damien Scieur. Average-Case Acceleration Through Spectral Density Estimation. \url{https://arxiv.org/abs/2002.04756}.
\bibitem{cun} Leonardo Cunha, Gauthier Gidel, Fabian Pedregosa, Damien Scieur, Courtney Paquette. Only Tails Matter: Average-Case Universality and Robustness in the Convex Regime. \url{https://arxiv.org/abs/2206.09901}.
\bibitem{hanke} Martin Hanke, \emph{Accelerated Landweber iterations for the solution of ill-posed equations}, Numerische Mathematik 60 (1991), 341--373. \url{https://doi.org/10.1007/BF01385727}.
\bibitem{erb} Wolfgang Erb, \emph{Accelerated Landweber methods based on co-dilated orthogonal polynomials}, Numerical Algorithms 68 (2015), 229--260. \url{https://doi.org/10.1007/s11075-014-9842-z}.
\bibitem{blog} Fabian Pedregosa, \emph{On the Link Between Optimization and Polynomials, Part 4} (2021). \url{https://fa.bianp.net/blog/2021/no-momentum/}.
\bibitem{mub} Chin-Hei Chan and Mao-Sheng Xiong. Spectral distribution of random matrices from mutually unbiased bases. \url{https://arxiv.org/abs/1912.10031}.
\bibitem{logdet} Luca Blanchi, \emph{The Log-Determinant Deficit of Random Subframes} (2026). \url{https://hexagonmath.org/abs/2612.09656}.
\end{thebibliography}
